\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\bd}{\partial}
\newcommand{\ind}[1]{\one_{\{#1\}}}
\newcommand{\ks}{\kappa}
\title{Frankl's conjecture at cube density $5/48$\\ and with bounded numbers of generators}
\hypersetup{pdfauthor={Andres Aguilera},pdftitle={Frankl's conjecture at cube density 5/48 and with bounded numbers of generators}}
\begin{document}
\maketitle
\begin{abstract}
Let $\F$ be a union-closed family with nonempty union of size $n$.
If $|\F\cup\{\varnothing\}|\ge(5/48)2^n$, some point belongs to at
least half the members. We prove a weighted version and obtain a
threshold of $5/16$ for a class of product measures. We also prove
the half-frequency conclusion when each member is the largest
member inside at most eight subsets of the ground set. This holds,
in particular, if at most three single-point additions to each
member leave the family. For two such additions the conclusion holds
under every positive inclusion-increasing weight. The proofs use a
transfer inequality for generators and edge boundaries in sections of
the cube. They are self-contained and require no computation.
Frankl's conjecture at one half remains open in general.
\end{abstract}

\section{Introduction}

Let $\F$ be a finite family of finite sets, closed under binary unions,
and put $I=\bigcup\F$, $n=|I|\ge1$. Frankl's conjecture asks whether
some $i\in I$ belongs to at least half the members. It remains open.
One approach is to ask how large a fraction of the cube suffices.
Balla, Bollob\'as and Eccles \cite{BBE} proved sufficiency of $2/3$,
Eccles \cite{Ec} lowered the threshold to $2/3-1/104$, and Karpas
\cite[Theorem~1.4]{Ka} obtained $1/2-c$ for an absolute $c>0$.
Long \cite[Theorem~1]{Lo} proved sufficiency of $17/48$. We lower
this sufficient density to $5/48$. We do not assert optimality.
For a related product-measure result see Gendler \cite[Theorem~2.6]{Ge}.

For $A\in\F$ write
\[
 \begin{aligned}
 R^+(A)&=\{i\in I\setminus A:A\cup\{i\}\notin\F\},\\
 J^+(A)&=\#\{B\subseteq I:A\text{ is the largest member of }\F
                           \text{ contained in }B\}.
 \end{aligned}
\]
A set $B$ containing no member contributes to no count. For example,
in $\F=\{\varnothing,I\}$ the count at $\varnothing$ is $2^n-1$.
Our generator bound concerns each of these counts, irrespective of how
many sets are needed to generate $\F$ by unions.

\begin{theorem}[Density]\label{density}
Some point belongs to at least half the members if
\[
 |\F\cup\{\varnothing\}|\ge (5/48)2^n.
\]
Let $V$ be positive and nondecreasing under inclusion on $\F$, with
$V(I)=1$. Under weights $V$ the same conclusion holds if
$2^{-n}\sum_{A\in\F}V(A)\ge5/48$.
More generally, let $\nu$ be a product measure with inclusion
probabilities $1/2\le r_i<1$. If $\sum_{A\in\F}\nu(A)V(A)\ge5/16$,
some point $i$ has frequency at least $r_i$ under weights $\nu(A)V(A)$.
\end{theorem}

\begin{theorem}[Generators]\label{generators}
If $J^+(A)\le8$ for every $A\in\F$, some point belongs to at least
half the members. In particular this holds if $|R^+(A)|\le3$ for all $A$.
\end{theorem}

\begin{theorem}[Two forbidden additions]\label{two}
If $|R^+(A)|\le2$ for every $A\in\F$, then for every positive
nondecreasing weight $V$ on $\F$ some point has weighted frequency
at least $1/2$.
\end{theorem}

\paragraph{Dual statements.}
Complementation gives an intersection-closed family
$\D=\{I\setminus A:A\in\F\}$ containing $\varnothing$.
Conversely these two conditions give a union-closed family with union $I$.
Call a member of $\D$ a row. Define the downward closure (or shadow)
of the family and the closure of a point in this shadow by
\[
 K=\downarrow\D=\{y:y\subseteq X\text{ for some }X\in\D\},
 \qquad \cl(y)=\bigcap_{X\in\D:\,X\supseteq y}X\quad(y\in K).
\]
No closure is assigned outside $K$. Write $X+i=X\cup\{i\}$ and
$X-i=X\setminus\{i\}$. Define
\[
 R(X)=\{i\in X:X-i\notin\D\},\qquad
 J_X=\#\{y\in K:\cl(y)=X\}.
\]
We call elements of $R(X)$ forced and the $y$ counted by $J_X$
generators. These are all generators, including $X$ itself.
For $X=I\setminus A$ the two quantities are exactly $R^+(A)$
and $J^+(A)$, by complementing $B$ as well. If $X-i$ is a row, any
generator of $X$ must contain $i$. Thus $J_X\le2^{|R(X)|}$.
Both $R$ and $J$ are nondecreasing among rows. For $X\subseteq Z$
intersect $Z-i$ with $X$ to see the first assertion. For the second,
adding $Z\setminus X$ injects generators of $X$ into those of $Z$.
Consequently the bounds can be tested on maximal rows of $\D$, or
minimal members of $\F$.

Put $W(X)=V(I\setminus X)$, positive and nonincreasing, normalized by
$W(\varnothing)=1$. Let $\pi$ have independent inclusion probabilities
$0<p_i\le1/2$, and write
\[
 \alpha=\sum_{X\in\D}\pi(X)W(X),\qquad
 P(X)=\pi(X)W(X)/\alpha,\qquad q_i=\Prob_P(i\in X).
\]
The dual forms we prove are as follows.
\begin{enumerate}
\item If $q_i>p_i$ for all $i$, then $\alpha<5/16$. For fair bits
the conclusion strengthens to $\alpha<5/48$. For fair bits and
$W=1$ we prove the more precise estimate
\begin{equation}\label{margin}
 |\D\cup\{I\}|\le (5/48)2^n-(2n-9)/3,\qquad n\ge5.
\end{equation}
Here the lower bound on $n$ is necessary for a violation.
\item With uniform rows, $J_X\le8$ for all $X$ implies some $q_i\le1/2$.
This includes $|R(X)|\le3$.
\item With fair bits, $|R(X)|\le2$ for all $X$ implies some $q_i\le1/2$
for every such $W$.
\end{enumerate}
Indeed complementing the product law gives $r_i=1-p_i$ and replaces
$q_i$ by $1-q_i$. Normalization of a weight by a constant leaves
frequencies unchanged.

\paragraph{Plan.}
We use two different laws on generators. Conditioning the product
law on a closure class gives an inequality for pivotal deletions.
This leads to an ordering in which the first zero of a row leaves
few possible subsets of its tail. A second law, obtained by resampling
bits in order, bounds the contribution from each tail. For eight
generators the remaining comparison involves the densities of two
shadows. For two forced elements we instead compare nested level sets
of the weight using a single choice of coefficients.

\section{Boundaries in the cube}\label{cube}

Identify sets with bit vectors, writing $X_i=\ind{i\in X}$.
Let $\mu$ denote uniform measure on the cube in use. For a real
function $v$ on $d$ bits write
\[
 \bd_i v=2^{-d}\sum_{y:\,i\notin y}|v(y+i)-v(y)|,\qquad
 \bd v=\sum_i\bd_i v.
\]
We write $\bd H$ for the boundary of an indicator. Each edge is counted
once. For nonnegative $v$, integrating the boundaries of $\{v>t\}$
over $t\ge0$ gives $\bd v$, by the identity for each edge separately.
The same integral of their densities gives $\E_\mu v$.

\begin{lemma}[Binary segments]\label{harper}
Among $m$ vertices of the $d$-cube the maximum number of internal
edges is $f(m)=\sum_{j=0}^{m-1}w(j)$, where $w(j)$ counts the ones in
the binary expansion of $j$. For $t=m/2^d$ the minimum normalized
boundary $\phi_d(t)$ satisfies
\[
 \phi_d(t)=\phi_d(1-t),\qquad
 \phi_d(t)=t+\tfrac12\phi_{d-1}(2t)\quad(0\le t\le1/2,\ d\ge1).
\]
\end{lemma}
\begin{proof}
We give a proof of this form of Harper's theorem \cite{Ha}.
The initial binary segment attains $f(m)$ by counting edges to
smaller numbers. To bound any set, its two sections of sizes $a,b$
have at most $\min(a,b)$ edges between them. Induction on dimension
therefore reduces to
$f(a+b)\ge f(a)+f(b)+\min(a,b)$.

For completeness use induction on $a+b$, with a zero summand immediate.
We have $f(2u)=2f(u)+u$ and $f(2u+1)=f(u)+f(u+1)+u$ by parity.
If $a=2u,b=2v$, apply induction twice to $(u,v)$.
If $a=2u,b=2v+1$, apply it to $(u,v)$ and $(u,v+1)$.
The two minima sum to $\min(2u,2v+1)$. Interchange $a,b$ if needed.
For $a=2u+1,b=2v+1$ use $(u,v+1)$ and $(u+1,v)$.
There is one extra unit from the parity formulas, and
$1+\min(u,v+1)+\min(u+1,v)\ge 1+2\min(u,v)$.
This proves the claim. The boundary count is $dm-2f(m)$.
Complementation gives symmetry and splitting the initial segment
at the midpoint gives the recurrence.
\end{proof}

\begin{lemma}\label{threshold}
Put $\theta_b=(4/3)2^{-b}$ for integers $b\ge1$. If $\mu(H)=z$,
then $\bd H\ge bz$ for $z\le\theta_b$. Also
\begin{equation}\label{profile}
 \bd H\ge bz-3(z-\theta_b)_+
 \quad(b\ge2,\ z\le2\theta_b),
\end{equation}
where $u_+=\max(u,0)$. For $b=2$ this holds on $[0,1]$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{harper}. Prove the first assertion for $b=1,2$
simultaneously by induction on dimension, starting at dimension zero.
For $z\le1/2$ the recurrence gives at least $z$, and for $z\le1/3$
the bound at $2z$ adds another $z$. For $1/2<z\le2/3$ apply the
recurrence at $1-z$ and the smaller-dimensional double bound at
$2z-1$, giving $(1-z)+(2z-1)=z$. Each further step in $b$ follows
by one recurrence since $2\theta_b=\theta_{b-1}$.

For $\theta_b\le z\le2^{1-b}$ iterate $b-1$ times. The final
complement has density $1-2^{b-1}z\le1/3$, giving at least
\[
 (b-1)z+2^{1-b}\,2(1-2^{b-1}z)=bz-3(z-\theta_b).
\]
One may add unused bits before iterating since the normalized boundary
is preserved. For $2^{1-b}\le z\le 2\theta_b$ the bound $(b-1)z$
suffices. For $b=2$ and $z\ge1/3$ use the complement bound $1-z$.
\end{proof}

Two elementary facts about product spaces will also be useful.
Increasing functions have nonnegative covariance (Harris--Kleitman
\cite{H,K}, a product case of \cite{FKG}). Condition on the last bit.
The expected conditional covariance is nonnegative by induction and
the two conditional means are increasing on a two-point space.
This proves the assertion, starting with constants. Negating one
function gives the reversed sign for opposite monotonicities.

For independent bits of parameters $p_i$ we have
\begin{equation}\label{variance}
 \Var_\pi v\le\sum_i p_i(1-p_i)\E_{-i}(v(y+i)-v(y))^2 ,
\end{equation}
where the expectation omits bit $i$. Indeed products of
$(y_i-p_i)/\sqrt{p_i(1-p_i)}$ indexed by subsets form an orthonormal
basis by independence and dimension. A squared coefficient on a
nonempty set $S$ contributes once to the variance and $|S|$ times on
the right, by differencing in each bit. In particular for a fair
indicator $H$ the right side is $\bd H/2$, so $\bd H\ge2z(1-z)$.

\begin{lemma}\label{ratio}
For $0\le x\le1$, any set of density $u\le1-x$ has boundary at least
$c(x)u$, where
\[
 c(x)=
 \begin{cases}
 3x&0\le x\le1/6,\\
 2x+1/6&1/6\le x\le1/4,\\
 8x/3&1/4\le x<1/3,\\
 \max(1,2x)&1/3\le x\le1 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
For $0<u\le2/3$ the ratio is at least one by Lemma~\ref{threshold}
and at least $2(1-u)$ by \eqref{variance}. For $u>2/3$ consider
the complement of density $z=1-u\ge x$. It suffices to obtain the
ratio $c(z)$ since $c$ is nondecreasing. Up to $1/6$ the boundary
is at least $3z$. From $1/6$ to $1/4$ the recurrence gives at least
$z+(1-2z)/2=1/2$, using the single bound at $1-2z\le2/3$.
Here $1/2-(1-z)(2z+1/6)=2(z-1/4)(z-2/3)\ge0$.
From $1/4$ to $1/3$ the double bound gives $2z/(1-z)\ge8z/3$
after division. The zero-density case is immediate.
\end{proof}

\section{Transfer and ordering}\label{transfer}

Use the law $P$ of the introduction. Given a row $X$, draw $Y$ from
$\pi$ conditioned on $\cl(Y)=X$. Put
\[
 u_i=\Prob(i\in X\setminus Y),\quad A_i=\Prob(i\notin X,\ X+i\notin K),
 \quad B_{ij}=\Prob(j\in X\setminus Y,\ j\notin\cl(Y-i)).
\]
In particular $B_{ii}=0$. The row index of $B$ records a deletion,
the column index a point that ceases to be forced by the generator.

\begin{lemma}[Transfer]\label{row}
For every $i$,
\begin{equation}\label{flow}
 q_i-p_i\le u_i-p_i A_i-(1-p_i)\sum_j B_{ij}/p_j .
\end{equation}
\end{lemma}
\begin{proof}
Set $\lambda_i=(1-p_i)/p_i$, $\lambda^S=\prod_{j\in S}\lambda_j$ and
$J_x^\pi=\sum_{\cl(y)=x}\lambda^{x\setminus y}$.
For $x=\cl(y)$ the mass of $y$ is
$P(x)\lambda^{x\setminus y}/J_x^\pi$. With $i$ fixed, write
$x\to z$ if $i\notin x$, $x+i\in K$ and $z=\cl(x+i)$.
Put $L=z\setminus(x+i)$ for this arrow. Adding $i$ to a generator
of $x$ gives a generator of $z$, since any row containing the augmented
generator contains $x+i$. Conversely a generator of $z$ whose deletion
of $i$ generates $x$ arises this way. Their total mass is
\[
 C_{xz}=P(z)\lambda^L J_x^\pi/J_z^\pi
 \le P(x)\lambda_i^{-1}J_x^\pi/J_z^\pi ,
\]
using $W(z)\le W(x)$. In a class whose row contains $i$, pair each
generator omitting $i$ with the one adding it. The former has
$\lambda_i$ times the mass of the latter. The unpaired generators
are exactly those counted by the arrows. Hence
\begin{equation}\label{pairing}
 q_i-\frac{u_i}{1-p_i}=\sum_{x\to z} C_{xz},\qquad
 B_{ij}=\sum_{x\to z:\,j\in L}C_{xz}.
\end{equation}
For the latter identity the lost points other than $i$ are exactly $L$.

Fix a destination $z$. Adding $i$ and any subset of $L$ to a generator
of $x$ gives distinct generators, so
\[
 J_z^\pi/J_x^\pi\ge\prod_{j\in L}(1+\lambda_j)
 =\prod_{j\in L}1/p_j\ge\sum_{j\in L}1/p_j .
\]
The product dominates the sum by induction since every factor is at
least two, with empty product one. If $z-i\notin\D$, adjoining all
of $L$ without $i$ gives an additional contribution $\lambda_i$ to
the ratio. Indeed its closure lies between $z-i$ and $z$, hence equals
$z$. This pays for the extra unit in
\begin{equation}\label{destination}
 \sum_{x\to z} C_{xz}\left(1+\sum_{j\in L}1/p_j\right)
 \le\sum_{x\to z} P(x)/\lambda_i .
\end{equation}
If $z-i\in\D$, the arrow from $z-i$ has empty $L$. Reserve its entire
right-hand term for $\sum_{x\to z} C_{xz}$, which is at most
$P(z)\le P(z-i)/\lambda_i$ by disjointness. The other terms pay
for the inner sums by the product estimate. Summing
\eqref{destination} over $z$ gives right side $(1-q_i-A_i)/\lambda_i$.
Substitute \eqref{pairing} and multiply by $1-p_i$.
\end{proof}

\subsection{Positive variation}

For a nonnegative function $h$ supported in an increasing set $F$
define its positive variation on a product cube by
\[
 \mathcal P_\pi(h)=\sum_i p_i(1-p_i)\E_{-i}(h(y+i)-h(y))_+ .
\]
For the fair cube we also use $\mathcal P(h)=2\mathcal P_\mu(h)$,
the sum of positive jumps divided by the number of vertices.

\begin{lemma}\label{compression}
We have $\mathcal P_\pi(h)\ge (1-\pi(F))\E_\pi h$. On a fair cube,
$\mathcal P(h)\ge c(x)\E_\mu h$ whenever $\mu(F)\le1-x$.
\end{lemma}
\begin{proof}
In direction $i$ replace the lower and upper values $a,b$ on every
edge by
\[
 T_i(a,b)=(\min(a,m),\max(b,m)),\qquad m=(1-p_i)a+p_i b.
\]
This preserves the weighted sum and the positive jump, moves mass
only upwards and is monotone in both arguments. With weights
$\omega=(1-p_i,p_i)$ and coordinatewise maximum $u\vee v$,
\[
 \sum_k\omega_k(T_i(u)_k-T_i(v)_k)_+
 \le\sum_k\omega_k(T_i(u\vee v)_k-T_i(v)_k)
 =\sum_k\omega_k(u_k-v_k)_+ .
\]
Applying this on each square shows that variation in any other
direction cannot increase. Earlier directions stay increasing by
monotonicity. After one pass the function is increasing, with support
still in $F$. Integrate over its positive superlevel sets $H$.
For their indicators the weighted positive variation equals the
right side of \eqref{variance}, hence is at least
$\pi(H)(1-\pi(H))\ge\pi(H)(1-\pi(F))$.
For the fair normalization $\mathcal P$ the variation is $\bd H$,
so Lemma~\ref{ratio} gives the second assertion.
\end{proof}

For each $j$ define the shadow in the cube without $j$ by
\[
 K_j=\downarrow\{X\in\D:j\notin X\},\qquad k_j=\mu_{-j}(K_j).
\]
Its complement $F_j$ is increasing. For $y\in K$ omitting $j$,
membership in $F_j$ is equivalent to $j\in\cl(y)$. Points
outside $K$ receive zero mass throughout.

\begin{lemma}[Small tail shadows]\label{order}
If every $q_i>p_i$, there is an ordering, relabelled $1,\ldots,n$,
such that
\[
 E_t=\{x\subseteq\{t+1,\ldots,n\}:[t-1]\cup x\in\D\},
 \qquad K(t)=\downarrow E_t
\]
satisfy $\pi_{>t}(K(t))<p_t$ for each $t$. For fair bits we may instead
require $\ks_t=\mu_{>t}(K(t))<1/3$ for all $t$, and start with any
point minimizing $k_j$. In both cases $E_{n-1},E_n$ are empty when
defined. In the fair case, without any sign hypothesis,
\begin{equation}\label{columns}
 \sum_i B_{ij}\ge c(k_j)u_j .
\end{equation}
\end{lemma}
\begin{proof}
Let $A$ be the set already ordered and $S=I\setminus A\ne\varnothing$.
For $j\in S$ and $a\subseteq A$ consider on $S-j$ the function
\[
 h_a(v)=\frac{\Prob(Y=a\cup v)}{\pi_{S-j}(v)}\ind{a\cup v\in F_j}.
\]
The factor before the indicator is decreasing. Indeed the density
of $Y$ relative to $\pi$ is $W(\cl(y))/(\alpha J_{\cl(y)}^\pi)$
on $K$ and zero elsewhere. The generator injection under inclusion
preserves the omitted set, so $J_x^\pi$ is nondecreasing. Thus positive
jumps occur only on entering $F_j$, and there the jump equals the
upper value. Summing masses and jumps over traces gives
\[
 \sum_a\E h_a=u_j,\qquad
 \sum_a\mathcal P_{\pi_{S-j}}(h_a)=\sum_{i\in S}(1-p_i)B_{ij}.
\]
Indeed the factor $p_i$ in the variation restores the upper endpoint's
product probability. In the fair normalization the last right side
becomes $\sum_{i\in S}B_{ij}$. Taking $A=\varnothing$ proves
\eqref{columns} by Lemma~\ref{compression}.

If for every $j\in S$ the event $A\cup v\in F_j$ had probability at
most $1-p_j$, the same would hold at every trace $a$ by monotonicity.
Lemma~\ref{compression} would give
$\sum_{i\in S}(1-p_i)B_{ij}\ge p_j u_j$ for each $j\in S$.
Summing \eqref{flow} over $S$ and retaining only columns in $S$
would contradict $\sum_{i\in S}(q_i-p_i)>0$. For fair bits the same
argument works with threshold $2/3$, using $c(1/3)=1$.

Choose any $j$ exceeding the relevant threshold as the next point.
The complementary event $A\cup v\in K_j$ says exactly that some
row contains the prefix and $v$ and omits $j$. This is the required
tail shadow. At the first step its fair density is $k_j$. Repeating
gives the order. A nonempty down-set on at most one remaining bit
has probability at least $1/2$, proving the last two emptiness claims.
\end{proof}

\section{Resampling within a section}\label{coins}

Let $E$ be any nonempty intersection-closed family, possibly a section
$E_t$, with a positive nonincreasing weight $W_E$. Use the restricted
product law on its coordinates. Write $x(y)$ for closure in $E$ on
$K_E=\downarrow E$. Fix any order, and for $y\in K_E$ put
\[
 G(y)=\{i:i\in x(y_{<i}\cup x(y)_{>i})\},\qquad
 v(y)=W_E(x(y))\prod_{i\in G(y)}p_i .
\]
The subscripts keep coordinates strictly before or after $i$.
Extend $v$ by zero. The set $G(y)$ increases within $K_E$ by
monotonicity of closure and is contained in $R_E(x(y))$, since the
argument testing $i$ lies in $x(y)-i$. Thus $v$ is nonincreasing.

\begin{lemma}\label{coin}
Start each row $x$ with mass $\pi(x)W_E(x)$. Scan its bits in order,
keeping the original bit unless the closure of the current set with
$i$ removed contains $i$. In that case resample it with probability
$p_i$ of a one. The final set $y$ has mass $\pi(y)v(y)$.
With fair bits, putting $g(y)=|G(y)|$, we have
\begin{align}
 2^{-d}\sum_{x\in E}W_E(x)&=\E_\mu v,\label{cmass}\\
 2^{-d}\sum_{x\in E}(2x_i-1)W_E(x)
 &=\E_\mu[v\ind{i\in G}]-\bd_i v,\label{csign}
\end{align}
where $d$ is the dimension of this cube.
\end{lemma}
\begin{proof}
The current closure stays equal to the initial row. Indeed a deletion
allowed by the test leaves the closure unchanged. Each resampled bit
therefore started at one. Conversely for a proposed $y$ the
starting row must be $x(y)$. Following its prescribed prefix, any
bit present in the row but absent in $y$ must be resampled, since
the test set then contains $y$. The other bits can always take their
prescribed values. The resampling decisions are exactly $G(y)$.
For every resampled bit the original factor $p_i$ remains and the
fresh outcome supplies the corresponding factor in $\pi(y)$. This
proves the mass formula. For fair bits the decision precedes the
fresh coin, so the expected sign on resampling falls from one to zero.
The final signed mass is $-\bd_i v$ by pairing endpoints. Adding
back the resampled mass proves \eqref{csign}.
\end{proof}

For an empty section take all contributions to be zero. In a fair
tail section with $\ks_t<1/3$, every positive superlevel of $v$ has
boundary at least twice its density by Lemma~\ref{threshold}. Hence
$\bd v\ge2\E_\mu v$. Summing \eqref{csign}, the total tail sign
in unnormalized row weights is at most
\begin{equation}\label{tail}
 \sum_{y\in K(t)}(g(y)-2)2^{-g(y)}W_t(x(y)),
 \qquad W_t(x)=W([t-1]\cup x).
\end{equation}
This holds for any choice of coin order in that section.

\section{The fair density bound}\label{fair}

Assume $q_i>1/2$ for all $i$. There is no row $I-i$, since intersecting
with it would pair every row containing $i$ with a distinct row of
at least the same weight omitting $i$. If $n\le4$, all remaining
proper nonempty rows have size at most $n/2$, and the empty row offsets
the possible top row in the sum of signs. Thus $n\ge5$.
For uniform rows add $I$ if absent. This preserves all strict
inequalities. For general weights use the original family.

Take the fair order of Lemma~\ref{order}. Define
\[
 B_\ell=2^{-n}\sum_{X\in\D}W(X)\sum_{j>\ell}(2X_j-1).
\]
Here and below $B_\ell$ denotes a sign sum, distinct from the
two-index pivotal masses $B_{ij}$. We omit the first coordinate and
bound $2^n(B_1+2\alpha)$. The top row contributes at most $n+1$.
In the class with first zero $t$, the prefix contributes
$a_1=0$ or $a_t=t-3$ for $t\ge2$ to the retained signs.
By \eqref{cmass} and \eqref{tail}, the class contributes at most
$M_t|K(t)|$, where
\[
 M_t=\max_{g\ge0,\ g\ {\rm integer}}(g+a_t)2^{-g},
 \qquad (M_1,M_2,M_3)=(1/2,1/4,1/2),\quad M_t=t-3\ (t\ge4).
\]
Indeed consecutive terms have difference $(1-g-a_t)2^{-g-1}$
in the forward direction. A negative summand after multiplication
by $W_t$ is still at most $M_t$.

Using $\sum_{j\ge0}2^{-j}=2$ and $\sum_{j\ge0}j2^{-j}=2$
(the second follows by subtracting half the series), we find
\[
 \sum_{t\ge1}2^{-t}M_t=\tfrac14+\tfrac1{16}+\tfrac1{16}+\tfrac14
 =\tfrac58,\qquad
 \sum_{t\ge n-1}2^{-t}M_t=4(n-3)2^{-n}.
\]
The two empty tails and $|K(t)|<2^{n-t}/3$ give
\begin{equation}\label{basic}
 2^n(B_1+2\alpha)\le(5/24)2^n+n+1-4(n-3)/3 .
\end{equation}
For uniform rows each retained coordinate has positive integral
sign sum before division by $2^n$. Thus $2^n B_1\ge n-1$ and
\eqref{basic} proves \eqref{margin}.

\subsection{Weights without an integral margin}

The residue $r_t$ of $2^{n-t}$ modulo three is one or two. Since
$|K(t)|\le(2^{n-t}-r_t)/3$, we can subtract
$\frac13\sum_{t=1}^{n-2} r_t M_t$ from \eqref{basic}.
Subtract another $1/2$ because $y=\varnothing$ in the first tail
has empty closure, no resampled bits and contributes zero in place
of $M_1$. For $n\ge8$,
\[
 \sum_{t=1}^{n-2}r_t M_t\ge \tfrac54+(n-5)(n-4)/2
 \ge 15-n-\tfrac32 .
\]
The second inequality holds at eight and only improves. This
absorbs $n+1-4(n-3)/3=(15-n)/3$.

Here are the small cases in detail. A tail with shadow size at most
five contains no triple and at most one pair, since a triple needs
eight subsets and two distinct pairs need at least six. A cap of
two allows at most one singleton and no larger row. The direct
coefficient of a row $x\in E_t$ is
$2|x|-(n-t)+a_t+2$.

\begin{itemize}
\item For $n=7$ the shadow caps are $21,10,5,2,1$. The first two
contributions are at most $10$ and $5/2$ using $M_t$ and the saving
at the empty row. The third has coefficient $2|x|-2$, so contributes
at most two. The last two contribute at most two each by $M_t$.
Including the top gives $53/2<80/3$.
\item For $n=6$ the last three caps are $5,2,1$, with coefficients
$2|x|-3,2|x|-1,2|x|+1$. Each gives at most one.
The first cap is ten and the coefficient is $2|x|-3$.
Without a triple there are at most five pairs, since six would
require four points and at least eleven subsets in the shadow.
The empty row then gives an upper bound $-3+5=2$.
A four-set is impossible, and two triples would require at least
$8+8-4=12$ subsets. For a unique triple there is room for at most
one pair outside it, since each such pair uses its own place and
at least one outside singleton. The internal pairs together with
singletons contribute at most two. Indeed if all three pairs occur,
the intersection of two is a singleton of weight at least that of
either, cancelling one positive term. The first tail thus contributes
at most $-3+3+1+2=3$. The full bound is $7+3+3=13<40/3$.
\item For $n=5$ the caps are $5,2,1$. In the first tail the coefficient
$2|x|-2$ lets the empty row offset the only possible pair.
The second and third coefficients are $2|x|-2$ and $2|x|$, with
no positive contribution under the caps. The bound is $6<20/3$.
\end{itemize}
In all cases $B_1+2\alpha\le5/24$. Since $B_1>0$, this proves the
weighted fair part of Theorem~\ref{density}.

\subsection{A bound retaining every sign}\label{all-signs}

We record an estimate for later use. For any family with $\varnothing$,
$n\ge5$, weights as above and the same shadow condition $\ks_t<1/3$,
\begin{equation}\label{octave}
 B_0+2\alpha\le1/4.
\end{equation}
No sign assumption is needed once the order is fixed. Indeed the
prefix now contributes $t-2$. Maximizing $(g+t-2)2^{-g}$ gives
$N_1=1/4$, $N_2=1/2$ and $N_t=t-2$ thereafter. The sum of
$2^{-t}N_t$ is $3/4$, with tail from $n-1$ equal to $4(n-2)2^{-n}$.
The empty row gives $-1$ instead of $1/4$. Including the top,
\[
 2^n(B_0+2\alpha)\le 2^n/4+(14-n)/3
 -\tfrac13\sum_{t=1}^{n-2}r_tN_t-5/4 .
\]
For $n\ge7$ the residue sum is at least $3/4+(n-4)(n-3)/2$,
which suffices at seven and increases thereafter. At six it is
$2/4+1/2+2+2=5$. At five the direct coefficients in the three
tails are $2|x|-3,2|x|-1,2|x|+1$. The caps above give contributions
at most $-2,1,1$ respectively. Adding seven gives at most seven,
as required.

\section{Product measures}\label{product}

Suppose now that all $q_i>p_i$ and take the product order of
Lemma~\ref{order}. For $n\le3$ the only possible row containing the
first point is the top. Its mass is at most $p_1/(1-p_1)$ times
the empty row's mass since all other odds of a one are at most one.
This contradicts $q_1>p_1$. Take $n\ge4$ and write, in base two,
\[
 L_i=\log_2\frac1{1-p_i},\qquad w_i=\frac{(1-p_i)L_i}{p_i},
 \qquad \sigma_i(X)=w_i\,\frac{X_i-p_i}{1-p_i}.
\]
These scores are $w_i$ at one and $-L_i$ at zero. Also $p_iw_i\le1/2$
since $r\log_2(1/r)$ decreases on $[1/2,1]$.

\begin{lemma}\label{entropy}
For a down-set $H$ of product probability $h$,
\[
 \sum_i p_iw_i\,\E_{-i}|\one_H(y+i)-\one_H(y)|
 \ge h\log_2(1/h),
\]
with value zero at $h=0$ on the right.
\end{lemma}
\begin{proof}
Induct on dimension from zero. Write $a\ge b$ for the probabilities
of its two sections in a bit of parameter $p$. Their nesting makes
the additional variation $(1-p)\log_2(1/(1-p))(a-b)$.
Put $\psi(r)=r\log_2(1/r)$, $\psi(0)=0$. The deficit after applying
induction to the sections is
\[
 \psi((1-p)a+pb)-(1-p)\psi(a)-p\psi(b).
\]
For fixed $a>0$ this is convex in $b\in[0,a]$, with second derivative
$(p/b-p^2/((1-p)a+pb))/\ln 2$ in the interior. Its chord from zero
to $a$ is exactly the additional variation. The case $a=0$ is trivial.
\end{proof}

In a tail $E_t$ put $d_t=\E_{\pi_{>t}} v$ with $v$ as in
Lemma~\ref{coin}. This is the total product mass of the weighted
tail before the prefix factor. Its sum of scores on coordinates after
$t$, with the same weights, is
\[
 \E_{\pi_{>t}}\left[v\sum_{i\in G}w_i\right]
 -\sum_{i>t}p_iw_i\,\E_{-i}|v(y+i)-v(y)|.
\]
Indeed a resampled bit loses score $w_i$ in expectation and pairing
the final values gives the negative variation since
$(1-p_i)L_i=p_iw_i$. Every positive superlevel of $v$ is a down-set
of probability at most $\pi_{>t}(K(t))<p_t$. Integration of
Lemma~\ref{entropy} bounds the subtracted term below by
$d_t\log_2(1/p_t)$.

Let $T=\alpha\sum_i\E_P\sigma_i>0$. As
$L_t+\log_2(1/p_t)\ge2$, the contribution to $T+2\alpha$ with
first zero $t$ is at most
\[
 (1-p_t)\prod_{i<t}p_i\,
 \E_{\pi_{>t}}\left[v\left(\sum_{i<t}w_i+\sum_{i\in G}w_i\right)\right].
\]
The two sums involve $m=t-1+|G|$ distinct coordinates.
Multiplying their sum by the product of those $m$ parameters gives
at most $m2^{-m}$, using $p_iw_i\le1/2$ term by term. As $W_t\le1$,
the contribution is at most
\[
 (1-p_t)\pi_{>t}(K(t))\max_{m\ge t-1}m2^{-m}
 \ \le\ \tfrac14\max_{m\ge t-1}m2^{-m}.
\]
The sum of these bounds for $t\ge1$ is $1/8+\frac14\sum_{m\ge1}
m2^{-m}=5/8$. The omitted tail from $t=n-1$ is
$(2n-2)2^{-n}$. The possible top contributes at most $(n+2)2^{-n}$
by the same product estimate. Thus
\[
 2\alpha<T+2\alpha\le5/8-(n-4)2^{-n}\le5/8 .
\]
This completes Theorem~\ref{density}.

\section{At most eight generators}\label{eight}

Suppose the rows are uniform, all $q_i>1/2$ and $J_X\le8$ for
every row. From now on $\alpha=|\D|/2^n$ refers to the original
family. Put $s=\mu(K)$, $b_i=\bd_i K$, and $k=\min_i k_i$,
with $K_j,k_j$ as in Section~\ref{transfer}. Since the generator
classes partition $K$, we have $s\le8\alpha<5/6$ by the density
theorem. In particular $I\notin\D$. Use the fair order starting
with $k_1=k<1/3$. Only $\ks_1=k$ is guaranteed to agree with the
corresponding $k_i$.

\subsection{Two density estimates}

We claim
\begin{equation}\label{ak}
 \alpha\le a(k)=
 \begin{cases}
 5/96+k/8&0\le k\le1/6,\\
 1/16+k/8&1/6<k<1/3 .
 \end{cases}
\end{equation}
Indeed, for $B_1+2\alpha$ the first tail contributes at most $k/4$.
All others together contribute at most
$(5/8-1/4)/3=1/8$ by the series in Section~\ref{fair}.
There is no top row, and $B_1>0$. This gives the second bound.

If $k\le1/6$, use $B_2+2\alpha$. In the first tail fix bit two
in each positive superlevel of the function from Lemma~\ref{coin}.
Each section has density at most $2k\le1/3$ in the remaining bits.
Averaging the double boundary estimate on both sections recovers
the same penalty of twice the mass using only directions after two.
The remaining coin count is at most $g$, and $g2^{-g}\le1/2$,
so the contribution stays at most $k/4$. The second tail has no
retained prefix sign and gives at most $2^{-2}(1/3)(1/2)=1/24$.
For $t\ge3$ the retained prefix sign is $t-4$. The maxima are
$N_{t-2}$ from Section~\ref{all-signs}, giving at most
$(1/3)(1/4)(3/4)=1/16$ in total. Since $B_2>0$, this proves
\eqref{ak}.

\subsection{Charging the exits from the shadow}

Return to the first generator law, now uniform within each class.
Write $v(y)=1/J_{\cl(y)}$ on $K$ and zero outside. This nonincreasing
function satisfies $\E_\mu v=\alpha$. Define
\[
 t_i=2^{-n}\sum_{X\in\D}(2X_i-1),\qquad
 \eta_i=2\E_\mu[v(y)\ind{i\in\cl(y)\setminus y}],
\]
\[
 L_i=2^{-n}|\{X\in\D:i\notin X,\ X+i\notin K\}|,
\]
taking integrands to be zero outside $K$. Write $T=\sum_i t_i$
and $G=\sum_i\eta_i$ in this section. Pairing edge endpoints gives
\begin{equation}\label{exits}
 t_i=\eta_i-\bd_i v>0,\qquad \eta_i\ge L_i\ge b_i/8 .
\end{equation}
Indeed the generator sign differs from the row sign by two on an
omission. Also $y+i\in K$ if and only if $\cl(y)+i\in K$ for $y\in K$,
since every row extending $y+i$ contains $\cl(y)$. Thus each row
counted by $L_i$ contributes its full class weight one to the
unnormalized exit variation, and each exiting edge carries at least
$1/8$.

Multiply \eqref{flow} by $2\alpha$ and sum over $i$. Since
$2\alpha u_j=\eta_j$, $\alpha A_i=L_i$, \eqref{columns} gives
\[
 T+\sum_i L_i\le\sum_i(1-c(k_i))\eta_i .
\]
Put $\rho=1-c(k)>0$. Subtracting and using \eqref{exits} yields
\begin{equation}\label{charge}
 \rho G-T\ge\sum_i\big[L_i+(c(k_i)-c(k))\eta_i\big]
 \ge \tfrac18\sum_i(\rho+c(k_i)) b_i .
\end{equation}

The sections $K^0,K^1$ at bit $i$ have densities $s+b_i,s-b_i$,
respectively, since $K^1\subseteq K^0$. Every extension of a point
in $K^0\setminus K^1$ omits $i$, so this difference lies in
$K_i\setminus K^1$. Applying opposite monotonicity to $K_i$
and the complement of $K^1$ gives
\begin{equation}\label{edgeprice}
 2b_i\le k_i(1-s+b_i),\qquad b_i\le k_i(1-s)/(2-k_i).
\end{equation}
In the fair orthonormal expansion of $\one_K$ used for
\eqref{variance}, the coefficient at $\{i\}$ is $-b_i$.
The variance is $s(1-s)$ and $\sum_i b_i$ counts squared
coefficients with weight twice their degree. Giving weight four to
degrees at least two yields
\[
 \sum_i b_i(1+2b_i)\ge4s(1-s).
\]

Set
\[
 R(s,k)=\min\left\{
 \frac{2-k}{2+k-2ks},\
 \frac{\rho+1}{1+2(1-s)/3},\
 \frac{\rho+2}{3-2s}\right\}.
\]
For $x=k_i$ we have $(\rho+c(x))/(1+2b_i)\ge R(s,k)$.
Indeed \eqref{edgeprice} permits replacing the denominator by the
larger $D(x)=1+2x(1-s)/(2-x)$. This is increasing and convex.
On $[k,1/3)$ its derivative is at most $36/25$, whereas the numerator
starts at one and has slopes at least two. Thus
$\rho+c(x)\ge D(x)/D(k)$ since $D(k)\ge1$.
On $[1/3,1/2]$ use the constant numerator and $D(1/2)$.
On $[1/2,1]$ the numerator is affine, so subtracting the smaller
endpoint ratio times $D$ gives a concave function nonnegative at
both ends. With \eqref{charge} we obtain
\begin{equation}\label{lower}
 \rho G-T\ge L(s,k)=\tfrac12s(1-s)R(s,k).
\end{equation}

\subsection{An upper estimate from internal edges}

Each omission in a generator gives one internal edge of its class,
by adding the omitted point. Conversely each internal edge arises
once in this way. Thus a class of size $J$ with $e$ internal edges
contributes $2e/J$ to $2^nG$. For $J=1,\ldots,8$ the maxima from
Lemma~\ref{harper} are $0,1,2,4,5,7,9,12$. In each case
\[
 2e/J\le\min(J-1,J/2,1+J/4,3).
\]
In particular $G\le\min(s/2,\alpha+s/4,3\alpha)$. If $s\le1/6$,
all positive superlevels of $v$ have triple boundary by
Lemma~\ref{threshold}. Then \eqref{exits} gives
$G=T+\bd v>3\alpha$, impossible. Thus $1/6<s\le8a(k)$.

Put $h=t_1$. Rows omitting point one have cube mass $(\alpha-h)/2$.
Their generators are exactly $K_1$ embedded with bit one zero, of cube
mass $k/2$. Apply the bound $J-1$ to those rows and $1+J/4$ to the rest.
This gives
\[
 G\le\frac{k-\alpha+h}{2}+\frac{\alpha+h}{2}
        +\frac{s-k/2}{4}=\frac{s}{4}+\frac{3k}{8}+h .
\]
In each class whose row contains point one, at most half the
generators omit it, by pairing. Hence $\eta_1\le(\alpha+h)/2$.
On the other hand $K^0\setminus K_1$ has density $s+b_1-k$ in the
smaller cube and all its points generate rows containing one.
Each carries weight at least $1/8$, so $\eta_1\ge(s+b_1-k)/8$.
Consequently
\[
 T\ge h\ge t=\max\{0,(s-k)/4-a(k)\}.
\]
Since $\rho-1\le0$, it follows that
\begin{equation}\label{upper}
 \rho G-T\le \rho(s/4+3k/8)-(1-\rho)t
 \le U(s,k)=(1-c_0)(s/4+3k/8)-c_0 t ,
\end{equation}
where $c_0=\min(3k,2k+1/6)\le c(k)$.

\subsection{Six polynomial comparisons}\label{six}

We show $L>U$ analytically. Fix $k$ and put $a=a(k)$.
The function $L$ is concave in $s$, being the minimum of positive
multiples of functions $s(1-s)/(A-Bs)$ for $A>B\ge0$. Their second
derivative is $-2A(A-B)/(A-Bs)^3$, and a minimum preserves concavity
by intersecting hypographs. The upper estimate $U$ is affine on
either side of $k+4a$. It therefore suffices to check
\[
 s_1=1/6,\qquad s_2=k+4a,\qquad s_3=8a .
\]
Indeed $4a\ge5/24$ and $4a-k\ge5/24-k/2>0$.
We use $R(s_j,k)\ge r_j$ with
$r_1=r_2=1-k$ and $r_3=1-2k/3$. Here $s_3\ge5/12$.

To check the first fraction of $R$, its deficit from one is
$2k(1-s)/(2+k-2ks)$, decreasing in $s$. At $s=0$ it is at most
$k$, and at $s=1/3$ it is at most $2k/3$. For the second fraction
the denominators are at most $14/9$ and $25/18$ for $s\ge1/6$ and
$s\ge5/12$, respectively. For $k<1/3$ we have
\[
 2-c(k)\ge\min(11/6-2k,2-8k/3)
 \ge\max\{(14/9)(1-k),(25/18)(1-2k/3)\}.
\]
For the latter comparison the minimum on the left has values
$11/6,10/9$ at $0,1/3$, and the maximum on the right has values
$14/9,175/162$. Each affine comparison follows at both endpoints.
For the third fraction use $3-c(k)\ge3-3k$ against denominators at
most $3$ and $13/6$. In the second case
$3-3k-(13/6)(1-2k/3)=5/6-14k/9>0$.

Thus $L(s_j,k)-U(s_j,k)$ is at least the following polynomial on
each piece of \eqref{ak},
\[
 P_j(k)=\tfrac12 s_j(1-s_j)r_j
 -(1-c_0)(s_j/4+3k/8)+c_0 t^{(j)},\qquad
 (t^{(1)},t^{(2)},t^{(3)})=(0,0,a-k/4).
\]
Here $t^{(j)}$ denotes the value of the positive part in
\eqref{upper}. For each indicated interval $[l,u]$ put
$z=(k-l)/(u-l)$. The entries are the four coefficients in the basis
$\binom3i z^i(1-z)^{3-i}$, $i=0,1,2,3$.
\[
\begin{array}{ccc}
\toprule
 j & [0,1/6],\ a=5/96+k/8 & [1/6,1/3],\ a=1/16+k/8\\
\midrule
 1&(72,26,7,15)/2592&(15,8,19,48)/2592\\
 2&(630,355,212,309)/20736&(6,2,1,6)/576\\
 3&(270,137,140,303)/15552&(13,5,13,41)/2592\\
\bottomrule
\end{array}
\]
For direct expansion, the first and last coefficients are $P_j(l)$
and $P_j(u)$. Add $(u-l)P_j'(l)/3$ to the first for the second
and subtract $(u-l)P_j'(u)/3$ from the last for the third. These
identities follow by differentiating the basis at its endpoints.
For instance on the first piece $P_1=1/36-23k/72+9k^2/8$
when written in powers of $k$. The endpoint $1/3$ in the table
is only a polynomial extension. The proof uses $k<1/3$ and retains
$c(1/3)=1$ for individual shadows.

All coefficients are strictly positive. Since the basis functions
are nonnegative and sum to one, all six polynomials are positive
on their intervals. This contradicts \eqref{lower} and \eqref{upper},
proving Theorem~\ref{generators}.

\section{Two forced elements with decreasing weights}\label{weighted}

Suppose that $|R(X)|\le2$ for all rows, with fair bits and positive
nonincreasing $W$, normalized as before. Assume all weighted signs
are positive. Then $n\ge5$. Fix the fair order of Lemma~\ref{order}.
The nested ideals
\[
 \D_z=\{X\in\D:W(X)\ge z\},\qquad 0<z\le1,
\]
contain $\varnothing$ and are intersection-closed. Their first-zero
shadows only shrink. Any subset of a retained row has the same closure
as before since the original closure is also retained. In particular
the forced sets do not change. Within one ideal suppress $z$ and put
\[
 \alpha=2^{-n}|\D_z|,\quad
 d_i=2^{-n}\sum_{X\in\D_z}(2X_i-1),\qquad T=\sum_i d_i .
\]
The signs can vary between ideals. By \eqref{octave} with unit weights,
\begin{equation}\label{ideal}
 T\le1/4-2\alpha .
\end{equation}

Fix also one coin order common to the ideals, now on the whole cube.
In each ideal use the unweighted $v$ and $G$ of Lemma~\ref{coin}.
Write
\[
 h_i=v\ind{i\in G},\qquad
 \tau_i=\E_\mu h_i,\qquad g_i=\tau_i-\tfrac12\bd h_i,\qquad C=1/12 .
\]
Each row contributes its probability of resampling $i$ to $2^n\tau_i$.
This probability is unchanged in every ideal retaining the row, by
the closure observation. Hence $\tau_i$ increases weakly with the
ideal and its increment is at most that of $\alpha$. Since a resampled
bit must be a forced one,
\begin{equation}\label{tau}
 \tau_i\le\alpha,\qquad d_i\ge2\tau_i-\alpha,\qquad
 \sum_i\tau_i\le2\alpha .
\end{equation}

\subsection{Two estimates for the total sign}

On any upward edge $y\to y+j$,
\[
 \tfrac12\sum_i|h_i(y+j)-h_i(y)|\le v(y)-v(y+j).
\]
For an exit this follows from $|G(y)|\le2$, and outside the shadow
both sides vanish. Inside, $G(y)\subseteq G(y+j)$. If unchanged
there is no variation. Otherwise $v(y)\ge2v(y+j)$, so each new
index costs at most the drop of $v$, as does each old one. There
are at most two indices. Summing and applying \eqref{csign} yields
$T\le\sum_i g_i$.

On its support $h_i\ge1/4$, so each positive superlevel has density
$u\le4\tau_i$. Apply \eqref{profile} with $b=2$ and integrate.
For $\tau_i>0$ use
$(u-1/3)_+\le u(1-1/(12\tau_i))_+$, obtaining
\begin{equation}\label{g}
 g_i\le\tfrac32(\tau_i-C)_+,\qquad
 g_i\le-\tau_i/2\ \ (\tau_i\le C/2),\qquad
 g_i\le-\tau_i\ \ (\tau_i\le C/4).
\end{equation}
The latter two inequalities follow by the triple and quadruple
thresholds $1/6$ and $1/12$ of Lemma~\ref{threshold}. All bounds
hold also for $\tau_i=0$.

For a second estimate, pair the endpoints of every cube edge.
Internal edges cancel in $T$. A boundary edge contributes positively
if deletion leaves the ideal and negatively if addition leaves it,
in units of $2^{-n}$. There are at most two such deletions per row,
so $T\le4\alpha-\bd\D_z$. The quintuple threshold $\theta_5=C/2$
and \eqref{profile} with $b=5$ give
\begin{equation}\label{small}
 T\le-\alpha\quad(\alpha\le C/2),\qquad
 T\le2\alpha-3C/2\quad(C/2\le\alpha\le2C/3).
\end{equation}

\subsection{One choice of coefficients for all ideals}

Choose the largest of the finitely many distinct ideals with
$\alpha\le3C/2=1/8$, marking its parameters by stars. If none exists,
\eqref{ideal} already contradicts positivity after integration in $z$.
Otherwise set
\[
 H=\{i:\tau_i^*>C\},\quad y_i=\tau_i^*/C-1,\qquad
 \lambda_i=\frac{3y_i}{1+4y_i}\quad(i\in H).
\]
By \eqref{tau}, $|H|\le2$, $0<y_i\le1/2$ and $0<\lambda_i\le1/2$.
We prove that every ideal satisfies
\begin{equation}\label{fixed}
 T\le\sum_{i\in H}\lambda_i d_i .
\end{equation}
For an ideal strictly larger than the chosen one, $\alpha>3C/2$ and
$\tau_i>C$ on $H$. Thus $d_i\ge2C-\alpha$ there. Since
$\sum_{i\in H}\lambda_i\le1$, we obtain
\[
 T\le3C-2\alpha\le-(\alpha-2C)_+\le\sum_{i\in H}\lambda_i d_i .
\]

For the remaining ideals write $a=\alpha/C\le3/2$ and $x_i=\tau_i/C$
for $i\in H$. The increment bound gives
\begin{equation}\label{increment}
 a-1/2+y_i\le x_i\le1+y_i ,
\end{equation}
since $\tau_i^*-\tau_i\le\alpha^*-\alpha$. Off $H$ we have $\tau_i\le C$
and $g_i\le0$.

First take $2/3\le a\le3/2$. We show $g_i\le\lambda_i d_i$ for each
$i\in H$. For $x_i>1$, $d_i/C\ge2x_i-a>0$ and
\[
 \frac{g_i}{d_i}\le\frac{(3/2)(x_i-1)}{2x_i-3/2}
 \le\frac{(3/2)y_i}{1/2+2y_i}=\lambda_i ,
\]
using the increasing ratio and \eqref{increment}. For $x_i\le1$
and $d_i\ge0$, use \eqref{g}. If $d_i<0$, then
$a-1/2\le x_i<a/2$, forcing $a<1$ and $x_i<1/2$.
For $x_i\le1/4$ we have $x_i\ge a-1/2\ge a/4$ and hence
\[
 g_i/C\le-x_i\le(2x_i-a)/2\le d_i/(2C)\le\lambda_i d_i/C .
\]
For $x_i>1/4$ we have $x_i\ge a/3$, using $1/4$ if $a\le3/4$
and $a-1/2$ otherwise. Then $g_i/C\le-x_i/2\le(2x_i-a)/2$
and the same last two inequalities apply. Summing proves \eqref{fixed}.

For $a\le1/2$ we have $T\le-\alpha$ by \eqref{small}. This suffices
since $d_i\ge-\alpha$ and the coefficients sum to at most one.
Finally let $1/2\le a\le2/3$. By \eqref{tau} and \eqref{increment},
\[
 -\lambda_i d_i/C\le3y_i(1-a-2y_i)_+\le3(1-a)^2/8 .
\]
The last step maximizes a quadratic at $y_i=(1-a)/4$. At most two
indices occur. By \eqref{small},
\[
 T/C\le2a-3/2\le-3(1-a)^2/4\le\sum_{i\in H}\lambda_i d_i/C .
\]
Indeed $2a-3/2+3(1-a)^2/4$ increases on this interval and equals
$-1/12$ at $2/3$. This completes \eqref{fixed}.

Integrate \eqref{fixed} over $0<z\le1$. Each row occurs for an interval
of length $W(X)$. The resulting linear combination of weighted signs
is nonpositive, yet every sign is positive and its coefficient is
either one or $1-\lambda_i\ge1/2$. This contradiction proves
Theorem~\ref{two}.

\section{Scope and exact checks}

The density bound concerns the cube on the union. For nonconstant
weights it concerns normalized total mass, which can be smaller than
the ordinary density. The generator and forbidden-addition hypotheses
are local conditions on the original family. Adjoining the empty set
in the uniform density argument need not preserve them. The proof
for eight generators uses uniform rows, while the result for arbitrary
monotone weights allows two forbidden additions. Frankl's conjecture
at one half remains open in general.

The accompanying Python programs independently check the transfer
and variation calculations on all $5\,096$ nonempty labelled
intersection-closed families in dimensions one through four, with
$119\,771$ family--order pairs for the coin calculation. They check
the small tail bounds, recover the six Bernstein expansions by rational
interpolation and compare the two density estimates separately by
rational intervals. None of the proofs invokes these programs.

\section*{Acknowledgments and AI-assisted research}
AI tools assisted in developing and checking the proofs, writing the
verification code and preparing the manuscript. These results have
not been formally verified. No claim of absolute priority is made.

\end{document}